\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={A counterexample to a saturation formula for triangular matrices},pdfauthor={Joshua Wicoff},pdfkeywords={ordered submatrix, matrix saturation, triangular pattern, forbidden configuration}}
\newcommand{\sat}{\operatorname{sat}}

\title{\vspace{-1.2cm}\Large\bfseries A counterexample to a saturation formula for triangular matrices}
\author{Joshua Wicoff\\[3pt]\small Independent Researcher\\[-1pt]
\small \href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}
\date{\small 31 December 2026\quad /\quad Preprint v1.0\quad /\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\begin{abstract}
\noindent Ireland asked whether a proposed saturation formula holds for each of twenty-two remaining triangular patterns of order four. For one of these patterns we give an eight-row, six-column saturated matrix with thirty-two ones, one fewer than predicted. Repeating a pair of sparse rows and adding columns gives a family for which the gap grows without bound. Reflection gives the corresponding conclusion for a second pattern.
\end{abstract}
\noindent{\small\textbf{Keywords}\quad ordered submatrix, matrix saturation, triangular pattern, forbidden configuration.}

\section{The question}
A zero-one matrix contains a pattern $T$ if some rows and columns, taken in increasing order, give a submatrix having a one wherever $T$ has a one. Extra ones are allowed. A matrix is $T$-saturated if it avoids $T$ and changing any single zero to one creates a copy. The minimum number of ones in such an $m$-by-$n$ matrix is $\sat(m,n,T)$.

Brahms, Duan, Geneson and Greene \cite[Problem 8.2]{bdgg} considered triangular patterns with ones on the diagonal. For patterns of order four, Ireland \cite[Proposition 6.2]{ire} gave strict examples for 42 of the 64 patterns and asked in Question 6.3 whether each of the other 22 satisfies
\[
                 \sat(m,n,T)=3(m+n-3)\qquad (m,n\ge4).
\]
Ireland records the entries above the diagonal in the order $12,13,14,23,24,34$. The last two words in the list are $100111$ and $110101$. Write $T$ for the first pattern and $T'$ for the second. We give a negative answer for both.

\begin{theorem}\label{bound}
For $m\ge8$ and $n\ge6$,
\[
   \sat(m,n,T)\le 2m+3n-2,\qquad
   \sat(n,m,T')\le 2m+3n-2 .
\]
In particular, the proposed value exceeds each saturation number by at least $m-7$.
\end{theorem}

\section{A small certificate}
Here are $T$ and an $8$-by-$6$ witness $W$:
\[
T=\begin{pmatrix}
1&1&0&0\\0&1&1&1\\0&0&1&1\\0&0&0&1
\end{pmatrix},\qquad
W=\begin{pmatrix}
1&1&0&1&1&1\\
1&1&0&1&0&1\\
1&1&0&0&1&1\\
0&0&1&0&0&1\\
0&0&1&0&0&1\\
1&0&1&1&1&0\\
1&1&1&1&1&0\\
1&1&1&1&1&1
\end{pmatrix}.
\]
The row weights of $W$ are $5,4,4,2,2,4,5,6$, summing to 32. In the following, a string of digits lists individual row or column indices. A copy on rows $i<j<k<\ell$ and columns $a<b<c<d$ requires $ab$ in row $i$, $bcd$ in row $j$, $cd$ in row $k$ and $d$ in row $\ell$.

\begin{lemma}\label{base}
The matrix $W$ is $T$-saturated.
\end{lemma}
\begin{proof}
Only rows 2 through 6 are possible as $j$. The triple $bcd$ cannot use column 1. In row 2 the triple must therefore be $246$. The only later row containing both 4 and 6 is the last, which leaves no room for $\ell$. In row 3 the triple must be $256$, with the same obstruction for 5 and 6. Rows 4 and 5 have only two ones each. For row 6 the triple must be $345$. The earlier rows containing 3 are rows 4 and 5, and neither has a one in a smaller column. This proves avoidance.

The table specifies a copy after each possible insertion. Take every indicated value of the variables independently.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Filled cell & Range & Rows & Columns\\
\midrule
$(i,3)$ & $i\in\{1,2,3\}$ & $i678$ & $1345$\\
$(2,5)$ & & $1278$ & $1245$\\
$(3,4)$ & & $1378$ & $1245$\\
$(i,a)$ & $i\in\{4,5\},\ a\in\{1,2\}$ & $i678$ & $a345$\\
$(i,4)$ & $i\in\{4,5\}$ & $12i8$ & $1246$\\
$(i,5)$ & $i\in\{4,5\}$ & $13i8$ & $1256$\\
$(6,2)$ & & $1678$ & $1245$\\
$(i,6)$ & $i\in\{6,7\}$ & $12i8$ & $1246$\\
\bottomrule
\end{tabular}
\end{center}
In each selection the filled cell is the only required one previously missing. For example, filling $(4,4)$ gives $12$ in row 1, $246$ in row 2, $46$ in row 4 and $6$ in row 8. The table covers $3+1+1+4+2+2+1+2=16$ distinct cells, all the zeros.
\end{proof}

Consequently $\sat(8,6,T)\le32<33$. This example has 48 cells, outside the range $mn\le42$ of the small cases reported for the 22 patterns in \cite{ire}.

\section{An unbounded gap}
\begin{proof}[Proof of Theorem~\ref{bound}]
Replace rows 4 and 5 together by $t=m-6$ rows each supported on columns $3,6$. Keep the first three and last three rows. No repeated row can supply the triple in the second row of a copy. None contains column 4 or 5, and none supplies a smaller column before 3. Hence the avoidance argument of Lemma~\ref{base} still applies. Every insertion certificate uses at most one repeated row. When needed choose the row being filled and renumber the last three rows. Thus saturation persists and the weight is $28+2t=2m+16$.

Now prepend $n-6$ columns, each supported precisely on the last three rows. Keep the original names for the old columns. A copy using any new column has a new first selected column. Its first selected row must be among the final three, leaving too few later rows. The old certificates persist. After filling a new zero in one of the first three rows, use that row and the last three rows, with the filled column followed by old columns $1,4,5$. After filling a new zero in a repeated row, use that row and the last three rows with the filled column followed by old columns $3,4,5$. In both cases the bottom rows supply the required triple, pair and final one. The resulting saturated matrix has weight
\[
               2m+16+3(n-6)=2m+3n-2 .
\]

Reflection across the antidiagonal exchanges positions $12$ and $34$, and $13$ and $24$, fixing $14$ and $23$. It carries $T$ to $T'$, preserves containment and single-cell insertions, and exchanges the host dimensions. This proves the second bound.
\end{proof}
The construction gives upper bounds only. The exact minima and the smallest failing dimensions remain undetermined here.

\section*{Authorship and disclosures}
Joshua Wicoff directed the research and approved public release. OpenAI's GPT Astra generated the proofs and manuscript and performed the mathematical checks, including a separate AI review. No independent human verification of the proofs is claimed. The author received no external funding and declares no competing interests.

\end{document}